\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage[letterpaper,hmargin=1.08in,top=1in,bottom=1in,headsep=.19in]{geometry}
\usepackage{amsmath,amssymb,amsthm,libertine}
\usepackage[libertine]{newtxmath}
\usepackage{microtype,booktabs,xcolor}
\usepackage[colorlinks=true,linkcolor=teal,citecolor=teal,urlcolor=teal,pdfauthor={Josh Winters},pdftitle={Tripod covers of absolute determinants and the area of a polar polygon},pdfsubject={polar polygon, mixed area, determinant, tripod cover, Ptolemy inequality},pdfkeywords={polar polygon, mixed area, determinant, tripod cover, Ptolemy inequality}]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}

\newcommand{\R}{\mathbb R}
\newcommand{\one}{\mathbf 1}

\newcommand{\conv}{\operatorname{conv}}
\ifdefined\pdfglyphtounicode
  \newcommand{\mapdelimiter}[2]{%
    \pdfglyphtounicode{#1big}{#2}\pdfglyphtounicode{#1Big}{#2}%
    \pdfglyphtounicode{#1bigg}{#2}\pdfglyphtounicode{#1Bigg}{#2}}
  \mapdelimiter{parenleft}{0028}\mapdelimiter{parenright}{0029}
  \mapdelimiter{bracketleft}{005B}\mapdelimiter{bracketright}{005D}
  \mapdelimiter{floorleft}{230A}\mapdelimiter{floorright}{230B}
  \mapdelimiter{ceilingleft}{2308}\mapdelimiter{ceilingright}{2309}
  \pdfglyphtounicode{summationtext}{2211}
  \pdfglyphtounicode{summationtext.1}{2211}
  \mapdelimiter{braceleft}{007B}\mapdelimiter{braceright}{007D}
\fi
\allowdisplaybreaks[1]
\begin{document}
\title[Tripod covers of absolute determinants]{Tripod covers of absolute determinants\\ and the area of a polar polygon}
\author{Josh Winters}
\address{FriendMachine}
\date{29 December 2026}
\begin{abstract}
Let $M$ be the table of absolute pairwise determinants of a finite
spanning list of planar vectors. We seek a sum of three-point
pseudometrics that dominates $M$ entrywise, charging each summand
$D$ its maximum of $2p^\top Dp$ over probability vectors $p$.
The minimum cost equals both the quadratic maximum for $M$ and
four divided by the area of the polar of the centrally symmetric
hull of the vectors. A maximizing law weights each polar edge by its length
divided by the norm of the corresponding primal vertex.
A circulation on the sides of the original polygon gives an
optimal cover. Applying the construction to two prescribed rows
of a Ptolemy pseudometric recovers a graph tensor bound of Wang,
Cao, Li and Gao. A six-point example shows why taking the maximum
of three such tables can fail.
\end{abstract}
\maketitle

\section{The covering problem}
Given vectors $v_i$ in the plane, how much does it cost to dominate
all parallelogram areas $|\det(v_i,v_j)|$ by sums of three-point
distances? Already for $(1,0),(0,1),(2,0)$ the areas fail a triangle
inequality. The vertices of a symmetric polygon will allow us to
replace this nonmetric problem by an exact decomposition.

On a finite nonempty set $V$, write $\Delta$ for its probability simplex.
For a symmetric nonnegative table $D$ with zero diagonal and
nonnegative edge weights $W$, put
\[
 Z(D)=\max_{p\in\Delta}2p^\top Dp,\qquad W:D=\sum_{i<j} W_{ij}D_{ij}.
\]
A \emph{tripod} is a pseudometric obtained by assigning the labels
in $V$ to at most three points of a metric space.
Its distances between distinct blocks $i,j$ have the form $a_i+a_j$
with nonnegative arms. Indeed, for three points take
$a_i=(d_{ij}+d_{ik}-d_{jk})/2$. Two points give a cut.
Define
\[
 L_3(W)=\max_{T\ \mathrm{tripod},\, Z(T)\le1}W:T .
\]
The maximum exists since $Z$ bounds every entry by testing two
equal masses and there are only finitely many partitions. A Ptolemy pseudometric satisfies
$D_{ij}D_{kl}\le D_{ik}D_{jl}+D_{il}D_{jk}$ for every ordered quadruple.
Write $B_{\rm PZ}$ for the same maximum over Ptolemy pseudometrics.
Every tripod is feasible after normalization, since in a quadruple
two of the four labels share a position. The three opposite
products are then zero and two equal nonnegative numbers.

Let $H(D)$ be the infimum of $\sum_a Z(T_a)$ over finite families of
tripods with $\sum_a T_a\ge D$ entrywise. Testing a probability vector
in each term and using homogeneity gives
\[
          Z(D)\le H(D),\qquad W:D\le L_3(W)H(D).
\]
These inequalities hold even if $D$ violates a triangle inequality.

\newpage
\begin{theorem}\label{main}
For a finite list $v_i\in\R^2$ set $M_{ij}=|[v_i,v_j]|$, where
$[x,y]=\det(x,y)$, and let $K=\conv\{\pm v_i\}$. If the list spans
the plane, then
\[
 H(M)=Z(M)=\frac{4}{\operatorname{area}(K^\circ)},\qquad
 K^\circ=\{x:v\cdot x\le1\ \text{for all }v\in K\}.
\]
There is an optimal cover exact on all pairs of labels $i,j$
for which $v_i$ and $v_j$ are vertices of $K$. In the nonspanning case
$M=0$.
\end{theorem}

This applies to the entrywise absolute value of any real skew matrix
$A$ of rank two. Choose $A_{ab}>0$. Since rows $a,b$ span,
$A_{ab}A_{ij}=A_{ai}A_{bj}-A_{aj}A_{bi}$. Take
$v_i=(A_{ai},A_{bi})/\sqrt{A_{ab}}$.

For example, the three vectors $(1,0),(0,1),(1,1)$ give unit
off-diagonal entries. The polar is the square $[-1,1]^2$ cut by
$|x+y|\le1$, of area three. The price is $4/3$, whereas three
singleton cuts of weight $1/2$ cost $3/2$ together.
The proof below explains how to combine cuts at no loss, by using
the star reduction of \cite{Star}. Section~\ref{graph} gives a second
proof of the two-vertex-cover result of \cite[Corollary~6(ii)]{Wang}.
Their contraction uses two line metrics and needs only the triangle
inequality. The polar formula here uses Ptolemy for the contraction.

\section{The maximizing law}
Take the vertices $v_0,\ldots,v_{2n-1}$ of $K$ counterclockwise,
renumbering locally so that $v_{i+n}=-v_i$. Work first with the
representatives $0,\ldots,n-1$. Each is an original vector up to sign.
For this restriction write $M$ as before.

Let $X_S$ denote the cut with entry $|\one_S(a)-\one_S(b)|$ at $a,b$.
Index the gap just before site $i$ by $i$ and put $d_i=v_i-v_{i-1}$
using the full polygon. For $i<j<i+n$ set $W_{ij}=[d_i,d_j]/2$.
This gives well-defined symmetric weights on distinct gaps modulo $n$
since $d_{i+n}=-d_i$. They are positive because the successive edge
directions turn strictly through a half turn in $n$ steps.
For a forward interval of sites $[i,j)$, taken modulo $n$, we have
\[
                    M=\sum_{0\le i<j<n}W_{ij} X_{[i,j)}.
\]
Indeed for $a<b<a+n$, the separating pairs of gaps have one index
in $(a,b]$ and the other in $(b,a+n]$. Bilinearity sums their weights
to $[v_b-v_a,-v_a-v_b]/2=[v_a,v_b]$.

For each of the $2n$ vertices set
\[
       \lambda_i=\frac{\text{length of the polar edge normal to }v_i}
                         {\|v_i\|_2},\qquad A=\operatorname{area}(K^\circ).
\]
The corresponding edge lies at distance $1/\|v_i\|_2$ from
zero. Summing the areas of the triangles from zero, with the
two opposite edges paired, gives $\sum_{i=0}^{n-1}\lambda_i=A$.
Put $p_i=\lambda_i/A$. At a fixed vertex $v_j$ the projection
$x\mapsto v_j\cdot x$ on the polar polygon ranges from $-1$
to $1$. The two boundary arcs between the extremes are monotone
for this projection, so its total variation is four. The absolute
change on edge $i$ is $\lambda_i|[v_i,v_j]|$. Thus $Mp=2\mathbf1/A$.
The nonnegative cut representation above makes the quadratic
concave on the probability simplex, proving $Z=4/A$ on these representatives.

Indeed each cut contributes a multiple of $p(S)(1-p(S))$, and
the constant potential makes the first derivative vanish on the simplex.
When $n=2$ the table is a single cut, proving the cover claim as well.

\subsection*{Relation to classical mixed area}
The quadratic bound also follows directly from the planar Minkowski
inequality for mixed area $V$ (see \cite{Mix}). For any law $q$ on the
full list let $Q=\sum_i q_i[-v_i,v_i]$ and let $P$ be a quarter turn of
$K^\circ$. Adding a segment to a polygon increases area by its length
times the width perpendicular to it, by slicing. Thus
$V([-v_i,v_i],P)=2\max_{x\in K^\circ}v_i\cdot x\le2$, using the convention
that twice $V$ is the cross coefficient in the area polynomial.
Applying the same calculation to pairs of segments gives
\[
 A\,2q^\top Mq=A\,\operatorname{area}(Q)\le V(Q,P)^2\le4 .
\]
The representatives already give equality. What remains is to realize
the bound by a cover. Here the special determinant form of the split
weights will supply a triangle inequality on the gaps.

\section{From an oriented circulation to a cover}
Assume $n\ge3$. We use the maximizing $p$ above. For distinct
gaps let
\[
 z_{ij}=1-2p([i,j)),\qquad F_{ij}=W_{ij}z_{ij}
\]
in forward cyclic order. This is skew, and $\sum_{j\ne i}F_{ij}=0$.
Indeed $(Mp)_i-(Mp)_{i-1}$ collects exactly the cuts changing at gap
$i$, oriented so that their chosen side contains $i$.

Normalize the lengths $\|d_i\|$ in any one norm to sum to one,
calling the results $t_i$. For any three gaps the quantities
$W_{ij}/(t_i t_j)$ satisfy the triangle inequalities, by taking
norms and absolute values in
\[
 [d_i,d_k]d_j=[d_j,d_k]d_i+[d_i,d_j]d_k.
\]
For a cyclic triple $i,j,k$ form
\[
 \lambda_{ijk}=t_iF_{jk}+t_jF_{ki}+t_kF_{ij}.
\]
The three arcs partition the sites. At most one $z$ is negative.
If $z_{ki}<0$, both $z_{ij}$ and $z_{jk}$ are at least $-z_{ki}$.
Thus $\lambda_{ijk}\ge0$ by $t_iW_{jk}+t_kW_{ij}\ge t_jW_{ki}$.
Extending by alternation, $\sum_{k\ne i,j}\lambda_{ijk}=F_{ij}$
by zero row sums. In other words $F$ is the sum of the forward
oriented triangle circulations, each counted once with this weight.

\subsection*{Cancellation}
Write $[S]$ for a formal symbol subject only to $[S^c]=-[S]$.
Represent an oriented edge of the circulation by the symbol for its
forward interval $S_{ij}=[i,j)$. We have expressed $\sum_{i<j} F_{ij}[S_{ij}]$
as a nonnegative sum of partition vectors $\sum_{S\in\pi}[S]$,
initially with three blocks each. If partitions contain opposite
sides $S,S^c$, take equal amounts of the two, exhausting at least
one coefficient. Delete those blocks and combine all their other
blocks into one partition. Its blocks cover the sites exactly once
and its vector is unchanged from the sum. Each partition retains at least
three blocks, since merging partitions of sizes $r,s\ge3$ gives
$r+s-2\ge4$ blocks. In particular neither deleted side reappears
in this merger. For each split this
eliminates all cancellations in finitely many steps, since the number
of partitions using either side decreases and no new block is
introduced. Later steps cannot recreate a missing side.

The signed coefficient of $[S_{ij}]$ remains $F_{ij}$. Thus a
balanced split disappears, and otherwise only its side of mass
below $1/2$ survives. On such a side $S$ the
remaining total coefficient is $W_{ij}(1-2p(S))$ for the corresponding
gap pair. Replace each partition by the star
$\sum_{S\in\pi}X_S/(1-2p(S))$ with its coefficient. Restore each
balanced cut separately with its original weight. This recovers $M$
exactly. Each star has constant potential at $p$, since on block $B$
its potential is $\sum_{S\in\pi}p(S)/(1-2p(S))+1$.

\subsection*{Reduction to three blocks}
For completeness we give the merging identity from \cite{Star}.
\begin{lemma}\label{lem:reduce}
For a partition into $k\ge3$ blocks of masses less than $1/2$,
the star $D=\sum_i X_i/u_i$ with $u_i=1-2y_i$ is a nonnegative
sum of tripods with constant potential at $y$. Here $y_i$ denotes
the mass of block $i$ and $X_i$ its cut.
\end{lemma}
\begin{proof}
The block masses sum to one, so $\sum_i u_i=k-2$.
Use induction, starting with $k=3$. Suppose $k\ge4$. For $i<j$
put $\nu_{ij}=u_i+u_j-1=1-2(y_i+y_j)$. If this is nonnegative set
\[
 D^{ij}=X_{i\cup j}+\sum_{r\notin\{i,j\}}\frac{\nu_{ij}}{u_r}X_r .
\]
For positive $\nu_{ij}$ this is $\nu_{ij}$ times the star after
merging the two blocks. For zero it is a balanced cut.

Choose real numbers $a_i$ such that $\beta_{ij}=a_i+a_j$
is nonnegative, vanishes on pairs with $\nu_{ij}<0$, and
$b_*=\sum_ia_i u_i>0$. To see existence, the pairs of mass
greater than $1/2$ intersect one another. Compare \cite[proof of Theorem~4]{Wang}. If some index is in none
of those pairs, take its coefficient equal to one and all others zero.
Otherwise they have a common index. Indeed if two intersect at
one index and a third avoids it, the three form a triangle and every
pair meeting all three lies in that triangle. This would leave an
unused index. Give the common index $-1/2$ and all others $1/2$.
Then $b_*=(k-2)/2-u_{\rm common}>0$ since the common index has
positive mass and $k\ge4$. Indeed zero mass at the common index
would force the other member of a heavy pair to have mass above
$1/2$, which is excluded.

Both choices satisfy the identity
\begin{equation}\label{eq:merge}
           \sum_{i<j:\,\nu_{ij}\ge0}\beta_{ij}D^{ij}=(k-3)b_* D .
\end{equation}
To verify it put $a_*=\sum_ia_i$,
$H=\sum_{i<j}\beta_{ij}\nu_{ij}$,
$H_i=\sum_{j\ne i}\beta_{ij}\nu_{ij}$ and
$c_i=\sum_{j\ne i}\beta_{ij}$. Direct summation gives
\[
 c_i=(k-2)a_i+a_*,\quad H=(k-2)b_*-a_*,\quad
 H_i=((k-4)a_i+a_*)u_i+b_*-a_* .
\]
On the pair of blocks $i,j$, the merged-block cuts contribute
$c_i+c_j-2\beta_{ij}$. The other cuts contribute
$(H-H_i)/u_i+(H-H_j)/u_j$. Adding, the part associated to $i$ is
$c_i-2a_i+(H-H_i)/u_i=(k-3)b_*/u_i$, and likewise for $j$.
This proves \eqref{eq:merge}. Divide by $(k-3)b_*$ and apply the
induction hypothesis to the smaller stars.
\end{proof}

Apply the lemma with $y=p$. Constant potential implies optimality
for each summand by cut concavity. Evaluating them all at $p$ gives
total cost exactly $Z(M)$.

\subsection*{Returning to the original list}
Express each input vector as the mean of a random signed vertex,
independently for different labels. Map the chosen vertex to its
opposite-pair representative. Expected absolute determinants dominate
the original ones by bilinearity and the triangle inequality for
absolute values. Pull back the same exact cover for each outcome and
multiply the terms by its probability. Pullback cannot increase $Z$,
since every law pushes forward. The resulting finite cover therefore
costs at most $4/\operatorname{area}(K^\circ)$. The representatives
already witness this lower bound on the full list. This proves
Theorem~\ref{main}.

\section{Two prescribed rows}\label{graph}

\subsection*{Conditional tensor interpretation and normalization}
Fix a field $\mathbb F$. On each edge put
$\sum_{a=1}^{2^{\lfloor tW_{ij}\rfloor}} e_a\otimes e_a$
for the edge $ij$.
Take the tensor product over edges and group the factors at each
vertex to obtain $T_{\mathbb F}(W;t)$. As in \cite[(2.5)]{Wang}, put
\[
 \Gamma_{\mathbb F}(W)=\lim_{t\to\infty}
 t^{-1}\log_2\operatorname{rank}_{\mathbb F} T_{\mathbb F}(W;t),
\]
where rank counts sums of products over the vertices.

\noindent\textbf{Tensor hypotheses.} For the tensor interpretation
alone, assume the spectral representation and exact rectangular
exponent specified below. Their two consequences are
\[
 L_3(W)\le\Gamma_{\mathbb F}(W)\le B_{\rm PZ}(W).
\]
For the upper bound we assume \cite[Proposition~3]{Wang}, which
represents the exponent by normalized spectral tables satisfying
Ptolemy and $Z\le1$.

For the lower bound we assume the exact rectangular matrix
multiplication exponent over every field \cite{Rectangular} in
the tensor rank formulation of \cite[(2.6) and Lemma~1]{Wang}.
Fixing internal edge labels and grouping vertices into three
blocks cannot increase rank. This yields a matrix multiplication
tensor with dimension exponents the three sums of crossing weights,
up to rounding errors of order $1/t$. In descending order
$x\ge y\ge z\ge0$ the assumed exponent is
\[
 U(x,y,z)=x+y+\frac{((x+y)z-xy)_+^2}{4xyz},
\]
with zero correction when $z=0$. The upper estimate in
\cite[Proposition~6.2]{ZhouCP} alone would not give this lower
bound. In particular the unit triangle gives
$\langle 2^t,2^t,2^t\rangle$ at integer $t$. The value
$\omega_{\mathbb F}=U(1,1,1)=9/4$ is part of the external input.
The formula also gives dual exponent $1/2$ by testing $(1,1,z)$.
Neither exponent is derived here from the determinant theorem.

To identify $U$ with the tripod optimum for this partition,
assign weights $x,y,z$ to pairs $12,13,23$. For $xyz>0$ put
$S=xy+xz+yz$ and $p=(xy,xz,yz)/S$. When $p_1\le1/2$, the
weights are $4Cp_ip_j$ with $C=S^2/(4xyz)=U$, so the mass
test gives the upper bound $C$. Equality holds at
$d_{ij}=(1-2p_k)/(4p_ip_j)$ for distinct $i,j,k$. Indeed
$4p_ip_jp_k(d_{ij}+d_{ik}-d_{jk})=(1-2p_j)(1-2p_k)\ge0$,
and $dp=\mathbf1/2$. The quadratic is concave on the simplex
by the arm representation, so $Z(d)=1$. For $xy>0$ and
$z\le xy/(x+y)$, use monotonicity from the endpoint and the
cut isolating vertex 1 to get $x+y$. If $y=0$ the same cut
suffices directly. Maximizing over partitions gives $L_3$.

Zhou asks whether $\Gamma_{\mathbb F}=L_3$ always holds
\cite[Problem~8.2]{Zhou}. We use the tensor inputs only for
the conditional tensor consequences.

\begin{corollary}
For any graph whose positive-weight edges meet a fixed set of at
most two vertices, $B_{\rm PZ}(W)=L_3(W)$.
\end{corollary}
\begin{proof}

Fix labels $a,b$ with $L=D_{ab}>0$ in a Ptolemy pseudometric.
Set $v_i=(D_{ai},D_{bi})/L$. By the two Ptolemy comparisons
\[
     L M_{ij}=\frac{|D_{ai}D_{bj}-D_{aj}D_{bi}|}{L}
                    \le D_{ij} ,
     \qquad L M_{ij}=D_{ij}\quad(i\text{ or }j\in\{a,b\}).
\]
For every nonnegative graph $W$ supported on pairs where
equality holds,
\[
             W:D\le L_3(W)\,\frac{4L}{\operatorname{area}(K^\circ)}
                         \le L_3(W) Z(D).
\]
All $a,b$ incident pairs are covered simultaneously. If $D_{ab}=0$
the two rows agree and a cut separating the two labels together
from the rest at cost $\max_j D_{aj}$ suffices for those rows.
The zero and single-row cases also follow directly from a cut.

In the cut case the cost is at most $Z(D)$. Maximizing proves
the corollary.
\end{proof}
We make no optimality assertion for the polar price when only two
rows must be covered.

\noindent\textbf{Conditional consequence.}
Under the tensor hypotheses above, squeezing between these
two equal quantities gives $\Gamma_{\mathbb F}(W)=L_3(W)$
over each fixed field.

\section{Why taking a maximum can fail}

For three fixed labels take the entrywise maximum $B$ of the
three lower tables obtained by the two-row construction. Even the finite assertion $H(B)=Z(B)$
fails. With the first three labels fixed, in zero-based indexing,
take
\[
 D=\begin{pmatrix}
 0&25&28&34&33&23\\
 25&0&21&27&22&27\\
 28&21&0&45&26&12\\
 34&27&45&0&28&45\\
 33&22&26&28&0&27\\
 23&27&12&45&27&0
 \end{pmatrix}.
\]
For each triple and quadruple, subtract the largest side or
opposite product from the sum of the other two. In lexicographic
order of increasing index tuples the respective slacks are
\[
 \begin{aligned}
  &(18,18,14,21,17,21,7,27,12,17,3,17,6,21,9,22,9,12,11,10),\\
  &(345,573,27,557,414,290,183,183,238,77,300,54,129,495,291).
 \end{aligned}
\]
Thus $D$ is a Ptolemy metric. Each lower table agrees with $D$
on its two prescribed rows and is bounded by $D$ everywhere.
Hence $B$ agrees with $D$ on rows $0,1,2$ and their transposes.
The remaining off-diagonal entries of $B$ are
$B_{34}=601/28$, $B_{35}=297/7$ and $B_{45}=146/7$.
Thus $B_{35}-B_{34}-B_{45}=3/28$. The quadratic of $B$ is
strictly concave on the simplex, with strictly positive maximizing
law $p$ of minimum $48506766/9081352271$.
For any dominating sum of tripods $D'=B+e$, the triangle
inequality forces $e_{34}+e_{45}\ge3/28$. Testing at $p$ and
taking the infimum gives
\[
 H(B)\ge Z(B)+\tfrac37p_4\min(p_3,p_5)> Z(B).
\]
This is an obstruction to
this method on the \textbf{auxiliary table only}. It neither separates
the original metric at its price nor excludes a cover just on
the three rows.

Here is a reproducible rational test of the numbers. Form the three
lower tables as above, take their maximum, and put
$C_{ij}=B_{i5}+B_{j5}-B_{ij}$ for $0\le i,j<5$. Check positive
leading principal minors of $C$ and solve $Cx=(B_{i5})_{i<5}$.
Then $p=(x,1-\one^\top x)$. The minors and solution numerators
are displayed below.
\[
  \begin{aligned}
  \text{minors}\quad&46,\ 1859,\ 33366,\ 75984381/49,\ 81732170439/2744\\
  18162704542\,p^\top={}&(3292330902, 169167663, 5154891969,\\&\quad 7156808204, 97013532, 2292492272).
  \end{aligned}
\]

\section*{Research process}
Josh Winters directed this research. AI agents developed the arguments,
wrote and tested code, and prepared the manuscript using OpenAI Codex.
The last example was checked with exact rational arithmetic in Python.
Claude Fable 5.2 and Claude Opus 5.5 independently reviewed
successive drafts. The tensor hypotheses were clarified after review.
No human verification of the mathematics is claimed.

\end{document}